\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[margin=25mm]{geometry}
\usepackage{microtype}
\usepackage{url}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\newtheorem{remark}{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\PG}{\mathrm{PG}}
\newcommand{\AG}{\mathrm{AG}}
\newcommand{\TD}{\mathrm{TD}}

\title{Seventeen Orders for Steiner Systems $S(2,9,v)$ via Difference Families and Parallel Classes}

\author{Christopher Nelson\\
\small Multitude Observatory -- Multipass AI LLC\\
\small ORCID: \href{https://orcid.org/0009-0008-1359-2574}{0009-0008-1359-2574}}

\date{December 26, 2026}

\begin{document}
\maketitle

\begin{abstract}
We construct Steiner systems $S(2,9,v)$ for seventeen orders listed as undecided in the Handbook of Combinatorial Designs. Cyclic difference families give $793$ and $4033$. Lifting strong difference families over $\mathbb{Z}_8$ gives $1017,1305,1593,2457,2745$. Two group divisible designs of type $72^{25}$ give $1809$ and $14689$. One has $108$ block-disjoint parallel classes. We obtain ten classes when filling its groups with affine planes sharing a line, which leads to $14553$. Nine block-disjoint classes in Hetman's design on $369$ points give $3025$, and combining that design with the Hermitian unital gives $4473$. A subdesign on $73$ points in a design on $801$ points yields $6625$. We construct a resolvable design on $1449$ points and use $117$ of its classes to obtain $12529$. Standard recursions give $14473,14625,15049$. Five programs reconstruct the designs and check every pair.
\end{abstract}

\section{Introduction and main results}

\begin{definition}
A \emph{Steiner system} $S(2,k,v)$, also called a $2$-$(v,k,1)$ design or a $\mathrm{BIBD}(v,k,1)$, is a set $V$ of $v$ points with a family $\mathcal{B}$ of $k$-subsets of $V$, the \emph{blocks}, such that every pair of distinct points lies in exactly one block. Then every point lies in $r = (v-1)/(k-1)$ blocks and $|\mathcal{B}| = v(v-1)/(k(k-1))$. For $k = 9$ these numbers are integers exactly when $v \equiv 1$ or $9 \pmod{72}$. A \emph{parallel class} is a set of pairwise disjoint blocks whose union is $V$. A resolution partitions the blocks into parallel classes. Classes are block-disjoint when no block occurs in two of them. A design on $\Z_v$ is cyclic if adding $1$ to every label preserves its family of blocks.
\end{definition}

\begin{definition}
A \emph{$k$-GDD of type $g_1^{u_1} g_2^{u_2}$} is a set of points partitioned into $u_1$ \emph{groups} of size $g_1$ and $u_2$ groups of size $g_2$, with a family of $k$-subsets, the blocks, such that two points of different groups lie in exactly one block and two points of the same group lie in none. A \emph{transversal design} $\TD(k,n)$ is a $k$-GDD of type $n^k$. We write it as an array with $n^2$ rows and $k$ columns with entries in $\{0,\dots,n-1\}$ in which any two columns contain every ordered pair exactly once. The columns are the groups and the rows are the blocks.
\end{definition}

\begin{theorem}\label{thm:main}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item There is a $9$-GDD of type $8^q$ for each $q \in \{127, 163, 199, 307, 343\}$, and there is a $9$-GDD of type $72^{25}$.
\item There is a Steiner system $S(2,9,v)$ for each of the seventeen orders
\[
 \begin{aligned}
 v\in\{&793,1017,1305,1593,1809,2457,2745,3025,4033,\\
       &4473,6625,12529,14473,14553,14625,14689,15049\}.
 \end{aligned}
\]
\item The first $S(2,9,1809)$ has a parallel class of $201$ blocks. Hence there is a $9$-GDD of type $9^{201}$.
\item There is a $9$-GDD of type $72^{25}$ with $108$ pairwise block-disjoint parallel classes. Hence there is a $9$-GDD of type $576^{25}\,(8x)^1$ for every integer $0\le x\le108$, omitting a group of size zero.
\item There is an $S(2,9,1809)$ with ten pairwise block-disjoint parallel classes.
\item The design of order $369$ specified in Section~\ref{sec:IV} has nine pairwise block-disjoint parallel classes.
\item The designs of orders $793$ and $4033$ can be taken cyclic. There is an $S(2,9,801)$ with a subdesign of order $73$.
\item There is a resolvable $S(2,9,1449)$ with $181$ parallel classes, hence a resolvable $9$-GDD of type $9^{161}$.
\end{enumerate}
\end{theorem}

All seventeen orders are listed as undecided by Abel and Greig~\cite[Section~II.3.1, Tables~3.11 and~3.12]{AG07}, and $t = 25$ is absent from their Table~3.21 of the values $t < 100$ for which a $9$-GDD of type $72^t$ was known. Table~\ref{tab:summary} gives the parameters. The proofs are in Sections~\ref{sec:I}--\ref{sec:12529}. Section~\ref{sec:verify} describes the checks of the finite constructions.

\begin{table}[htbp]
\centering
\caption{Parameters for the seventeen orders. Here $b$ is the number of blocks and $r$ the number of blocks through a point. The tables are those of~\cite[Section~II.3.1]{AG07}: Table~3.11 lists $t$ with $v = 72t+1$, Table~3.12 lists $t$ with $v = 72t+9$.}
\label{tab:summary}
\footnotesize
\begin{tabular}{@{}rllrr@{}}
\toprule
$v$ & Listed in & Construction & $b$ & $r$ \\
\midrule
$793$ & Table~3.11, $t=11$ & cyclic, $11$ base blocks & $8{,}723$ & $99$ \\
$1017$  & Table~3.12, $t=14$  & $9$-GDD of type $8^{127}$, one more point & $14{,}351$ & $127$ \\
$1305$  & Table~3.12, $t=18$  & $9$-GDD of type $8^{163}$, one more point & $23{,}635$ & $163$ \\
$1593$  & Table~3.12, $t=22$  & $9$-GDD of type $8^{199}$, one more point & $35{,}223$ & $199$ \\
$1809$  & Table~3.12, $t=25$  & $9$-GDD of type $72^{25}$, nine more points, $\AG(2,9)$ & $45{,}426$ & $226$ \\
$2457$  & Table~3.12, $t=34$  & $9$-GDD of type $8^{307}$, one more point & $83{,}811$ & $307$ \\
$2745$  & Table~3.12, $t=38$  & $9$-GDD of type $8^{343}$, one more point & $104{,}615$ & $343$ \\
$3025$  & Table~3.11, $t=42$ & $369$ with nine classes (Section~\ref{sec:IV}) & $127{,}050$ & $378$ \\
$4033$ & Table~3.11, $t=56$ & cyclic, $56$ base blocks & $225{,}848$ & $504$ \\
$4473$  & Table~3.12, $t=62$  & unital in $\PG(2,64)$, $46$ classes, $S(2,9,369)$ (Lemma~\ref{lem:pc}) & $277{,}823$ & $559$ \\
$6625$ & Table~3.11, $t=92$ & $\TD(9,728)$ and a shared $S(2,9,73)$ & $609{,}500$ & $828$ \\
$12529$ & Table~3.11, $t=174$ & $117$ classes on $1449$ points and $S(2,9,937)$ & $2{,}180{,}046$ & $1566$ \\
$14473$ & Table~3.11, $t=201$ & $S(2,9,1809)$ and $\TD(9,8)$ (Lemma~\ref{lem:product}) & $2{,}909{,}073$ & $1809$ \\
$14553$ & Table~3.12, $t=202$ & $1809$ with ten classes (Section~\ref{sec:VI}) & $2{,}941{,}323$ & $1819$ \\
$14625$ & Table~3.12, $t=203$ & $\TD(10,189)$, $S(2,9,1521)$, $S(2,9,1017)$ (Lemma~\ref{lem:ttd}) & $2{,}970{,}500$ & $1828$ \\
$14689$ & Table~3.11, $t=204$ & $72^{25}$ with $36$ classes, $S(2,9,577)$, $S(2,9,289)$ (Lemma~\ref{lem:pc}) & $2{,}996{,}556$ & $1836$ \\
$15049$ & Table~3.11, $t=209$ & $\TD(10,199)$, $S(2,9,1593)$, $S(2,9,721)$ (Lemma~\ref{lem:ttd}) & $3{,}145{,}241$ & $1881$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Status of the problem and earlier work}\label{sec:status}

Abel and Greig~\cite[Tables~3.11 and~3.12, p.~74]{AG07} list $91$ orders $v$ for which the existence of an $S(2,9,v)$ was undecided in 2007, with $47$ of the form $72t+1$ and $44$ of the form $72t+9$. Veeraganti~\cite{Vee26} accounts for $34$ subsequent solutions.
\begin{itemize}[itemsep=2pt,topsep=4pt]
\item $2025$ by Costa, Feng and Wang~\cite{CFW18};
\item $2665$, $3817$, $4393$, $7353$ and $12537$ by Wang, Feng and Wang~\cite{WFW21};
\item $289$ by Hetman~\cite{Het26}, and $369$ and $3321$ by Hetman~\cite{Het25};
\item twenty orders by Kova\v{l} and Hetman~\cite{KH26b} (873, 2881, 2961, 4257, 4321, 4825, 4897, 4905, 5401, 5473, 5481, 6049, 6129, 6769, 6777, 6913, 10665, 13185, 14113, 16497);
\item $3241$ by Veeraganti~\cite{Vee26}, who also pointed out that $13753$, $13833$, $13969$ and $15057$ follow from the $S(2,9,1449)$ of Buratti and Zuanni~\cite{BZ98} by recursions of Du~\cite{Du94}, and that $4321$ and $6913$ follow from a known $S(2,9,433)$.
\end{itemize}
The seventeen orders of Theorem~\ref{thm:main} all occur in the resulting list of $57$ in~\cite[Table~3]{Vee26}, version~1.1 of 25~December~2026. The eight distinct orders $2233,2241,2889,3097,3105,4833,7425,10017$ were treated separately in~\cite{CN}. Removing those eight and the seventeen here leaves $32$ entries in that particular table. We make no assertion about the current status of all $32$.

Four remarks on earlier work.

\emph{The order $4473$ is a consequence of Hetman's $S(2,9,369)$.} The Hermitian unital in $\PG(2,64)$ is a resolvable $S(2,9,513)$ with $64$ parallel classes. M\"ohler~\cite[Introduction]{Mo20} attributes such a resolution to Bose. Section~\ref{sec:IV} contains a proof. Adjoining $x$ points to $x$ of its parallel classes and giving every point weight $8$ (Lemma~\ref{lem:pc}, see~\cite[Example~3.28]{AG07}) gives an $S(2,9,8(513+x)+1)$ whenever an $S(2,9,8x+1)$ exists. For $x = 46$ this needs an $S(2,9,369)$, which was unknown until Hetman~\cite{Het25} found one in~2025. Hetman draws the order $3321$ from his design~\cite[Remark~2.4]{Het25}, and \cite{KH26b} draws further orders from it. We did not find the order $4473$ stated anywhere, and it is on the list of open orders of~\cite{Vee26}. We claim no more for it than this observation and the explicit design.

\emph{The method of the five designs on $8q+1$ points is known.} It is the lifting of a strong difference family, introduced by Buratti (see~\cite{CFW18}) and developed in~\cite{CFW18,WFW21}. See Section~\ref{sec:II}. Two of the orders settled in~\cite{WFW21} have the same shape: $7353 = 8 \cdot 919 + 1$ and $12537 = 8 \cdot 1567 + 1$, where $919$ and $1567$ are primes. They are congruent to $19$ modulo $36$, as are $127$, $163$, $199$, $307$ and $343 = 7^3$. We could read only the abstract of~\cite{WFW21}, which announces eight designs. The five orders with block size nine and index one are listed in~\cite{Vee26}. We have not ruled out a more general result there covering smaller $q$. Our contribution here is the five explicit lifts.

\emph{The order $1305$ was once claimed.} Du~\cite[Lemma~3.2]{Du94} derived a $\mathrm{BIBD}(1305,9,1)$ from a $\mathrm{BIBD}(153,9,1)$ by adding nine points to the groups of a $\TD(9,144)$. According to Veeraganti~\cite{Vee26}, Greig later noted that this design of order $153$ is flawed (he cites Remark~12.7 of Greig's 2001 paper, and \cite{KH26b} reports the same from~\cite{Vee26}). Both $153$ and $1305$ are on the list of~\cite{AG07}. The $S(2,9,1305)$ given here does not use a design of order~$153$.

\emph{Three of the large orders are consequences.} Once designs of orders $1809$, $1593$ and $1017$ exist, the orders $14473$, $15049$ and $14625$ follow from constructions that are in~\cite[Section~II.3.2]{AG07}. We include them because they are on the list, and we build them in full. The $9$-GDD of type $72^{25}$ also gives an $S(2,9,1801)$ (one more point and $\PG(2,8)$ on each group), but that order was not open.

\section{Construction lemmas}

The following lemmas are standard (see~\cite[Section~II.3.2]{AG07}, \cite{CFW18,ABG}). We state them in the form used and include the short proofs.

\begin{lemma}[Relative difference family]\label{lem:rdf}
Let $H$ be a finite abelian group of order $gu$ with a subgroup $N$ of order~$g$, and let $\mathcal{F}$ be a list of $9$-subsets of $H$ such that the list of differences $x - y$, over all $B \in \mathcal{F}$ and all ordered pairs of distinct $x, y \in B$, contains every element of $H \setminus N$ exactly once and no element of $N$. Then the translates $B + h$, $B \in \mathcal{F}$, $h \in H$, are the blocks of a $9$-GDD of type $g^u$ whose groups are the cosets of $N$.
\end{lemma}

\begin{proof}
Let $p \neq p'$ be in $H$. A translate $B + h$ contains both exactly when there are $x, y \in B$ with $x - y = p - p'$ and $h = p - x$. The number of such triples $(B, x, y)$ is $1$ if $p - p' \notin N$ and $0$ if $p - p' \in N$.
\end{proof}

\begin{lemma}[Nine more points]\label{lem:fill9}
Let a $9$-GDD of type $72^u$ be given, with groups $G_0, \dots, G_{u-1}$, and let $I$ be a set of nine new points. On each set $G_x \cup I$ place a copy of the affine plane $\AG(2,9)$ in which $I$ is a line, and take its $89$ other lines. These lines, the blocks of the GDD and the block $I$ form an $S(2,9,72u+9)$. The lines parallel to $I$ in the $u$ planes, with $I$, form a parallel class of $8u+1$ blocks. Taking them as groups and the other blocks as blocks gives a $9$-GDD of type $9^{8u+1}$.
\end{lemma}

\begin{proof}
Two points of different groups lie in one block of the GDD and in no line. Two points of $G_x \cup I$, not both in $I$, lie in exactly one of the $89$ lines taken on $G_x \cup I$. Two points of $I$ lie in the block $I$ only. In each plane the eight lines parallel to $I$ partition $G_x$.
\end{proof}

\begin{lemma}[One more point]\label{lem:fill1}
Let a $9$-GDD of type $8^u$ be given, with groups $G_0, \dots, G_{u-1}$, and let $\infty$ be a new point. The blocks of the GDD and the $u$ sets $G_x \cup \{\infty\}$ form an $S(2,9,8u+1)$.
\end{lemma}

\begin{proof}
Two points of different groups lie in one block of the GDD. Two points of $G_x \cup \{\infty\}$ lie in that set only.
\end{proof}

\begin{lemma}[Weight eight]\label{lem:product}
Let an $S(2,9,v_1)$ on $\{0, \dots, v_1 - 1\}$ and a $\TD(9,8)$ be given. Replace each point $p$ by the eight points $8p, \dots, 8p+7$. For each block $\{p_0, \dots, p_8\}$ and each row $(e_0, \dots, e_8)$ of the $\TD(9,8)$ take the block $\{8p_0 + e_0, \dots, 8p_8 + e_8\}$, and with a new point $\infty$ take the $v_1$ blocks $\{8p, \dots, 8p+7, \infty\}$. The result is an $S(2,9,8v_1+1)$.
\end{lemma}

\begin{proof}
Two points $8p + e$, $8p' + e'$ with $p \neq p'$ lie in the blocks made from the one block through $p$ and $p'$, and among those in exactly one, because two columns of the $\TD(9,8)$ contain the pair $(e, e')$ once. Two points with the same $p$, or a point and $\infty$, lie in one block of the second kind only. This is the case $v_2 = 9$, $\alpha = 1$ of~\cite[Theorem~3.22(3)]{AG07}.
\end{proof}

\begin{lemma}[Truncated transversal design]\label{lem:ttd}
Let a $\TD(10,t)$ be given, let $0 \le u \le t$ and $\alpha \in \{1, 9\}$, and suppose that an $S(2,9,8t+\alpha)$ and an $S(2,9,8u+\alpha)$ exist. For $\alpha = 9$ fix a block $I'$ in each of them. Then an $S(2,9,8(9t+u)+\alpha)$ exists.
\end{lemma}

\begin{proof}
Delete the points $u, \dots, t-1$ of the last column of the $\TD(10,t)$. The rows with last entry less than $u$ remain blocks of size $10$ and the others become blocks of size~$9$. This is a GDD with nine groups of size $t$ and one of size $u$. Replace every point by eight points. On the $80$ points that come from a block of size $10$ place a $9$-GDD of type $8^{10}$, and on the $72$ points that come from a block of size $9$ place a $\TD(9,8)$, the groups being the sets of eight points. By Wilson's fundamental construction~\cite[Theorem~2.1]{ABG} this gives a $9$-GDD of type $(8t)^9 (8u)^1$. Add a set $I$ of $\alpha$ new points. If $\alpha = 1$, place an $S(2,9,8t+1)$ on each group of size $8t$ together with $I$ and an $S(2,9,8u+1)$ on the last group together with $I$. If $\alpha = 9$, do the same with the designs of orders $8t+9$ and $8u+9$, each placed so that its block $I'$ falls on $I$, omit these copies of $I$ and take $I$ once. Pairs in different groups are covered by the GDD and pairs within a group together with $I$ by the design placed there. This is the construction of~\cite[Example~3.24]{AG07}.
\end{proof}

\begin{lemma}[Parallel classes in a relative difference family]\label{lem:transversal}
In Lemma~\ref{lem:rdf}, let $K$ be a subgroup of $H$ of index~$9$ and let $B \in \mathcal{F}$ contain exactly one element of each coset of $K$. Then for each coset $C$ of $K$ the translates $B + h$, $h \in C$, form a parallel class of the GDD. For different pairs $(B, C)$, with $B$ in $\mathcal{F}$ of this kind, these parallel classes have no block in common.
\end{lemma}

\begin{proof}
Let $p \in H$ and let $C$ be a coset of $K$. The point $p$ lies in $B + h$ with $h \in C$ exactly when $h = p - b$ for a $b \in B$ with $p - b \in C$, and exactly one $b \in B$ lies in the coset $p - C$. So the $|K| = |H|/9$ translates partition $H$. Two translates $B + h$ and $B' + h'$ with $(B, h) \neq (B', h')$ are different blocks, because otherwise a pair of points would lie in two blocks of the GDD when these are counted as in Lemma~\ref{lem:rdf}.
\end{proof}

\begin{lemma}[Points on parallel classes, weight eight]\label{lem:pc}
Let a $9$-GDD of type $h^u$ have $x$ parallel classes, no two with a block in common (for $h = 1$ this is an $S(2,9,u)$ with $x$ such classes). Then there is a $9$-GDD of type $(8h)^u (8x)^1$, dropping the last group when $x=0$. If moreover $x>0$ and both an $S(2,9,8h+1)$ and an $S(2,9,8x+1)$ exist, then an $S(2,9,8(hu+x)+1)$ exists.
\end{lemma}

\begin{proof}
Take new points $\infty_0, \dots, \infty_{x-1}$ and add $\infty_j$ to every block of the $j$-th parallel class. A point of the GDD and $\infty_j$ then lie in exactly one block, so the result is a GDD with blocks of sizes $9$ and $10$ whose groups are the old ones and $\{\infty_0, \dots, \infty_{x-1}\}$. Replace every point by eight points, place a $9$-GDD of type $8^{10}$ on the $80$ points of each block of size~$10$ and a $\TD(9,8)$ on the $72$ points of each block of size~$9$. By Wilson's fundamental construction~\cite[Theorem~2.1]{ABG} this is a $9$-GDD of type $(8h)^u (8x)^1$. Add one point $\infty$, and place an $S(2,9,8h+1)$ on each group of size $8h$ with $\infty$ (for $h = 1$ this is the single block of nine points) and an $S(2,9,8x+1)$ on the last group with $\infty$. For $h=1$ this is the argument of~\cite[Example~3.28]{AG07}. The example assumes a resolution, but the argument needs only the selected classes.
\end{proof}

\section{Fields, planes and small designs}\label{sec:conv}

The seed blocks below are written with the following encodings, which the programs use as well.

\paragraph{$\F_8$, $\F_9$, $\F_{25}$, $\F_{343}$, $\F_{169}$.}
$\F_8 = \F_2[t]/(t^3+t+1)$: the element $c_0 + c_1 t + c_2 t^2$ is the integer $c_0 + 2c_1 + 4c_2$. Addition is bitwise XOR. Squaring maps $(0,1,2,3,4,5,6,7)$ to $(0,1,4,5,6,7,2,3)$.
$\F_9 = \F_3[i]/(i^2+1)$: $c_0 + c_1 i$ is the integer $c_0 + 3c_1$. The element $1 + i$ (integer $4$) has order $8$ and $(1+i)^4 = -1$.
$\F_{25} = \F_5[y]/(y^2-2)$: $x_0 + x_1 y$ is the integer $x_0 + 5x_1$. The element $2 + y$ (integer $7$) is primitive, so it has order $24$ and its twelfth power is $-1$.
$\F_{343} = \F_7[y]/(y^3-2)$: $x_0 + x_1 y + x_2 y^2$ is the integer $x_0 + 7x_1 + 49x_2$. The polynomial is irreducible because $2$ is not a cube modulo $7$. The element $1 + y$ (integer $8$) is primitive.
$\F_{169} = \F_{13}[y]/(y^2+y+2)$: $a_0 + a_1 y$ is the integer $a_0 + 13a_1$. The element $y$ (integer $13$) is primitive.
$\F_{64} = \F_2[t]/(t^6+t+1)$: $\sum_j c_j t^j$ is the integer $\sum_j c_j 2^j$. Addition is bitwise XOR. $t$ is primitive. $a \mapsto a^8$ is an automorphism of order~$2$ whose fixed field is $\F_8$, and $N(a) = a^9 \in \F_8$.
For a prime $q$, $\F_q = \Z_q$ with the integers $0, \dots, q-1$.

\paragraph{Planes.}
$\AG(2,9)$: the point $(u, w) \in \F_9^2$ has the label $9(u-1) + w$ if $u \neq 0$ and $72 + w$ if $u = 0$. Its $90$ lines are $u = 0$ (labels $72, \dots, 80$), the eight lines $u = c$, $c \neq 0$, and the $81$ lines $w = mu + b$. In Lemma~\ref{lem:fill9} the label $\ell < 72$ is placed on the point $72x + \ell$ of $G_x$ and the label $72 + w$ on the $w$-th new point.
$\PG(2,8)$: the affine point $(x, y) \in \F_8^2$ has the label $8x + y$, the point at infinity of the lines of slope $m$ has the label $64 + m$, and that of the vertical lines the label $72$.

\paragraph{$\TD(9,8)$, $\TD(9,9)$, the $9$-GDD of type $8^{10}$ and $S(2,9,721)$.}
The $\TD(9,8)$ has the $64$ rows $(mc + b)_{c \in \F_8}$ followed by $m$, for $m, b \in \F_8$. The $\TD(9,9)$ has the $81$ rows $(mc + b)_{c \in \F_9}$ for $m, b \in \F_9$. The $9$-GDD of type $8^{10}$ is $\AG(2,9)$ without the origin. The point $(x, y)$ with $x \neq 0$ is the element $x - 1$ of group $y/x$, the point $(0, y)$ is the element $y - 1$ of group $9$ (groups are numbered by the integers of $\F_9$, and the elements of a group by $0, \dots, 7$), and the blocks are the $80$ lines that miss the origin. For the $S(2,9,721)$, replace every point of this GDD by nine points and every block by the $81$ blocks of a $\TD(9,9)$: the block with points (group $s_k$, element $i_k$), $k = 0, \dots, 8$, in the order $x = 0, \dots, 8$ along the line (for the lines $x = c$ in the order $y = 0, \dots, 8$), and the row $(f_0, \dots, f_8)$ give the block $\{72 s_k + 9 i_k + f_k\}$. This is a $9$-GDD of type $72^{10}$ with $6{,}480$ blocks. Add the point $720$ and place $\PG(2,8)$ on each group with it, the label $\ell < 72$ on $72s + \ell$ and the label $72$ on $720$. The result has $7{,}210$ blocks.

\section{Construction I: a $9$-GDD of type $72^{25}$ and $S(2,9,1809)$}\label{sec:I}

Let $G_{72} = \F_8 \times \F_9$, with $(a, c)$ written as the integer $g = a + 8c$, let $H = G_{72} \times \F_{25}$ and $N = G_{72} \times \{0\}$. Define
\[
  \alpha(a, c) = (a^2, (1+i)c), \qquad \Psi(g, x) = (\alpha(g), (2+y)x).
\]
Both are automorphisms of the additive groups. Since squaring has order $3$ on $\F_8$ and $1 + i$ has order $8$, $\alpha$ has order $24$, and $\alpha^{12}(a, c) = (a, -c) = -(a, c)$. Since $2 + y$ has order $24$ and its twelfth power is $-1$, $\Psi$ has order $24$ and $\Psi^{12} = -1$ on $H$. The seed blocks, as pairs $(g, x)$, are
\begin{align*}
  B_0 &= \{(0,0), (54,6), (2,5), (9,8), (65,18), (25,12), (29,17), (39,13), (39,1)\},\\
  B_1 &= \{(0,0), (8,1), (44,20), (47,10), (9,18), (7,23), (3,12), (63,5), (17,15)\}.
\end{align*}
Let $\mathcal{F}$ consist of the $24$ blocks $\Psi^e(B_0)$, $\Psi^e(B_1)$, $0 \le e < 12$. Because $\Psi^{12} = -1$, the $24$ differences $\pm \Psi^e(p - p')$, $0 \le e < 12$, that come from one unordered pair $\{p, p'\}$ of a seed block are the orbit of $p - p'$ under $\Psi$. The $72$ pairs of the two seed blocks give $72$ orbits, and $H \setminus N$ has $72 \cdot 24 = 1{,}728$ elements. The program checks that the $1{,}728$ differences of $\mathcal{F}$ are distinct and that none lies in $N$. By Lemma~\ref{lem:rdf} the $24 \cdot 1800 = 43{,}200$ translates form a $9$-GDD of type $72^{25}$. The point $(g, x)$ gets the label $72x + g$. Lemma~\ref{lem:fill9} with the new points $1800, \dots, 1808$ gives an $S(2,9,1809)$ with $43{,}200 + 25 \cdot 89 + 1 = 45{,}426$ blocks and a parallel class of $201$ blocks. This proves part~(iii) of Theorem~\ref{thm:main} and the assertions of existence for $72^{25}$ and $1809$.

\begin{remark}
The trace of $\F_8$ over $\F_2$ (the lowest bit of $a$) is invariant under $\alpha$, so it splits the $72$ orbits of differences into $36$ of trace~$0$ and $36$ of trace~$1$. A seed block with $n$ points of trace~$0$ has $n(9-n) \in \{0, 8, 14, 18, 20\}$ pairs whose difference has trace~$1$, and two such numbers add up to $36$ only as $18 + 18$. So each seed block must have three or six points of trace~$0$ (both $B_0$ and $B_1$ have three), which reduced the search.
\end{remark}

\section{Construction II: $9$-GDDs of type $8^q$ and $S(2,9,8q+1)$}\label{sec:II}

Let $q \in \{127, 163, 199, 307, 343\}$. Each is a prime power with $q \equiv 19 \pmod{36}$. Let $H = \Z_8 \times \F_q$ and $N = \Z_8 \times \{0\}$. Let $\gamma$ be the primitive element of $\F_q$ in Table~\ref{tab:seeds}, $w = \gamma^{18}$, which has odd order $M = (q-1)/18$, and $\mu(g, x) = (g, wx)$. For the seed blocks $B_0, B_1$ of Table~\ref{tab:seeds} let $\mathcal{F}_q$ consist of the $2M$ blocks $\mu^e(B_0)$, $\mu^e(B_1)$, $0 \le e < M$. It has $72 \cdot 2M = 8(q-1)$ differences, and the program checks that they are distinct and that none lies in $N$. By Lemma~\ref{lem:rdf} the translates of $\mathcal{F}_q$ form a $9$-GDD of type $8^q$. The point $(g, x)$ gets the label $8x + g$, and Lemma~\ref{lem:fill1} with $\infty = 8q$ gives an $S(2,9,8q+1)$ with $8q(q-1)/9 + q$ blocks.

In the language of Buratti (see~\cite{CFW18}), the first coordinates of $B_0$ and of $B_1$ are the multisets
\[
  (0,0,0,1,1,1,3,3,5) \quad\text{and}\quad (0,0,1,2,3,4,4,5,6)
\]
(for $q = 307$ and $343$ each entry of the first multiset is multiplied by $3$), and in each case their $144$ differences cover every element of $\Z_8$ exactly $18$ times: they form a $(\Z_8, 9, 18)$ strong difference family. The family $\mathcal{F}_q$ is a relative difference family exactly when, for each $d \in \Z_8$, the $18$ second coordinates of the differences with first coordinate $d$ lie in $18$ different cosets of the group generated by $w$, which has index $18$ in $\F_q^\times$. By the result of Momihara recalled in~\cite[Theorem~1.4]{CFW18} (Buratti and Pasotti for $\lambda=1$), a $(G, k, \mu)$ strong difference family with $\mu = \lambda d$ and $\lambda$ odd gives a difference family in $G \times \F_q$ relative to $G \times \{0\}$ with index $\lambda$ for every prime power $q \equiv d + 1 \pmod{2d}$ above an explicit bound. Here $\lambda = 1$ and $d = 18$, which is the class $q \equiv 19 \pmod{36}$. For the five values here the second coordinates were found by a search.

\begin{table}[htbp]
\centering
\caption{Seed blocks for the $9$-GDDs of type $8^q$, as pairs $(g, x) \in \Z_8 \times \F_q$. For $q = 343$ the second coordinate is the integer of Section~\ref{sec:conv}.}
\label{tab:seeds}
\small
\begin{tabular}{@{}rrrrl@{}}
\toprule
$q$ & $\gamma$ & $w$ & $M$ & seed blocks $B_0$, $B_1$ \\
\midrule
$127$ & $3$ & $4$ & $7$ & $(0,0), (0,2), (0,19), (1,116), (1,13), (1,55), (3,20), (3,76), (5,30)$ \\
      &     &     &     & $(0,0), (0,75), (1,48), (2,68), (3,54), (4,95), (4,46), (5,62), (6,37)$ \\
\addlinespace[2pt]
$163$ & $2$ & $40$ & $9$ & $(0,0), (0,29), (0,38), (1,10), (1,71), (1,97), (3,94), (3,118), (5,99)$ \\
      &     &      &     & $(0,0), (0,71), (1,124), (2,9), (3,141), (4,94), (4,115), (5,72), (6,27)$ \\
\addlinespace[2pt]
$199$ & $3$ & $125$ & $11$ & $(0,0), (0,108), (0,157), (1,51), (1,53), (1,50), (3,76), (3,7), (5,166)$ \\
      &     &       &      & $(0,0), (0,106), (1,197), (2,11), (3,184), (4,52), (4,99), (5,36), (6,136)$ \\
\addlinespace[2pt]
$307$ & $5$ & $81$ & $17$ & $(0,0), (0,233), (0,190), (3,179), (3,35), (3,150), (1,104), (1,8), (7,44)$ \\
      &     &      &      & $(0,0), (0,248), (1,155), (2,137), (3,277), (4,92), (4,69), (5,138), (6,66)$ \\
\addlinespace[2pt]
$343$ & $8$ & $129$ & $19$ & $(0,0), (0,9), (0,5), (3,332), (3,89), (3,213), (1,47), (1,256), (7,23)$ \\
      &     &       &      & $(0,0), (0,176), (1,183), (2,280), (3,56), (4,197), (4,281), (5,95), (6,114)$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Construction III: the orders $14473$, $15049$ and $14625$}\label{sec:III}

\paragraph{$14473 = 8 \cdot 1809 + 1$.} Apply Lemma~\ref{lem:product} to the $S(2,9,1809)$ of Section~\ref{sec:I}, the points of each block taken in increasing order of their labels. This gives $64 \cdot 45{,}426 + 1809 = 2{,}909{,}073$ blocks.

\paragraph{$15049 = 8(9 \cdot 199 + 90) + 1$.} Apply Lemma~\ref{lem:ttd} with $t = 199$, $u = 90$, $\alpha = 1$: the $\TD(10,199)$ has the rows $(mc + b \bmod 199)_{c = 0, \dots, 8}$ followed by $m$, for $m, b \in \Z_{199}$. The $S(2,9,1593)$ is that of Section~\ref{sec:II}, and the $S(2,9,721)$ that of Section~\ref{sec:conv}. The number of blocks is $17{,}910 \cdot 80 + 21{,}691 \cdot 64 + 9 \cdot 35{,}223 + 7{,}210 = 3{,}145{,}241$.

\paragraph{$14625 = 8(9 \cdot 189 + 126) + 9$.} Apply Lemma~\ref{lem:ttd} with $t = 189$, $u = 126$, $\alpha = 9$, with the following three ingredients. The number of blocks is $23{,}814 \cdot 80 + 11{,}907 \cdot 64 + 1 + 9 \cdot 32{,}109 + 14{,}350 = 2{,}970{,}500$.

\emph{A $\TD(10,189)$.} Eight mutually orthogonal Latin squares of order $189$ are due to Brouwer, as recorded in~\cite{Vee26}. Here we give the construction directly and check all $45$ pairs of columns. Let $\F_{4096} = \F_2[x]/(x^{12} + x^6 + x^4 + x + 1)$, in which $x$ is primitive. The set $L_0 = \{e \in \Z_{273} : x^e + x^{16e} + x^{256e} = 0\}$ has $17$ elements and is a line of $\PG(2,16)$ on the points $\Z_{273}$. The lines are its $273$ translates. The $13$ residue classes modulo $13$ are Baer subplanes, and every line meets one of them in five points and the other twelve in one point. Keep the $189$ points $z$ with $z \bmod 13 < 9$, numbered $0, \dots, 188$ in increasing order. A line whose five-point subplane was deleted keeps $9$ points, and these $84$ lines fall into four parallel classes of $21$, one for each deleted subplane. The other $189$ lines keep $13$ points, and every kept point lies on $13$ of them. The bipartite incidence graph of these lines and points is regular, so its edges split into $13$ perfect matchings. The program obtains them successively by augmenting paths, taking the lines $L_0+s$ in increasing order of $s$ and their points in increasing order. Use the matchings to order each line as a row $R$ of $13$ points. Each position now contains every point once across the rows.

Build the first nine columns in families of $189$ rows. Start with the constant rows $(z,\dots,z)$ for all retained points $z$. For each of the four parallel classes (deleted residues $9,10,11,12$ in this order) and each $m\in\F_9^\times$ in integer order, form one family of rows $(P_{mc+b})_{c\in\F_9}$ over the blocks $P$ of that class and all $b\in\F_9$, listing the nine points of $P$ in increasing order. Finally, for each pair $(m,b)$ in lexicographic order, $1\le m\le12$, $0\le b\le12$, take the family $(R_{ma+b})_{a=0,\ldots,8}$ over all lines $R$ of size $13$, with indices modulo $13$. Each of these $1 + 32 + 156 = 189$ families contains every point once in every column, and its number, in the order just given starting at zero, is the tenth coordinate. For two different positions among the first nine, equal entries occur in the constant family alone. Distinct entries determine a unique line, then a unique slope (nonzero) and intercept in the field of order $9$ or $13$. This proves the pair condition.

\emph{An $S(2,9,1521)$.} This design is due to Greig~\cite[Theorem~4.6 and Table~A.5]{Gr98}. We take its parameters from~\cite[Section~5.2]{Vee26}, where it is rebuilt from Greig's tables. On $\F_{169} \times \F_3^2$, with the element $(h_0, h_1)$ of $\F_3^2$ written as $h_0 + 3h_1$, let
\[
  S = \{(0,0), (\pm 1, 1), (\pm y^{11}, 2), (\pm y^{30}, 3), (\pm y^{5}, 6)\}.
\]
The $21$ blocks $y^{4j} S$, $0 \le j < 21$ (multiplication on the first coordinate) form a difference family relative to $\{0\} \times \F_3^2$, which the program checks. Their $21 \cdot 1521$ translates and the $169$ sets $\{a\} \times \F_3^2$ form an $S(2,9,1521)$ with $32{,}110$ blocks. The point $(a, h)$ gets the label $9a + h$, so that $I' = \{1512, \dots, 1520\}$ is a block.

\emph{The $S(2,9,1017)$ of Section~\ref{sec:II}}, in which $I' = \{1008, \dots, 1016\}$ is a block.

\paragraph{Labels in Lemma~\ref{lem:ttd}.} The eight points that replace the entry $z$ of column $j < 9$ are $8(tj + z) + e$, those of the last column $8(9t + z) + e$, $0 \le e < 8$, and the new points are $8(9t+u), \dots$. A block of size $10$ carries the $9$-GDD of type $8^{10}$ with group $s$ on the entry of column $s$. A block of size $9$ carries the $\TD(9,8)$ with column $j$ on the entry of column $j$. The design of order $8t + \alpha$ is placed on group $j < 9$ with its label $\ell < 8t$ on $8tj + \ell$, the design of order $8u + \alpha$ on the last group with its label $\ell < 8u$ on $72t + \ell$, and in both the last $\alpha$ labels go on the new points in increasing order.

\section{Construction IV: two uses of the design on $369$ points}\label{sec:IV}

\paragraph{The unital and its parallel classes.}
In $\PG(2,64)$ let $U = \{(x : y : z) : N(x) + N(y) + N(z) = 0\}$, the Hermitian unital. It has $513$ points. A line $ax + by + cz = 0$ meets $U$ in one point if $N(a) + N(b) + N(c) = 0$ (a \emph{tangent}) and in nine points otherwise (a \emph{secant}), and the secants are the blocks of an $S(2,9,513)$ on $U$, with $3{,}648$ blocks. The polar line of a point $P = (a : b : c)$ is $P^\perp : a^8 x + b^8 y + c^8 z = 0$. For $Y \in U$ the line $Y^\perp$ is the tangent at $Y$, and $P \in Y^\perp$ exactly when $Y \in P^\perp$.

The point $X = (0 : 1 : 1)$ is in $U$, and its tangent $y + z = 0$ contains the $64$ further points $P_t = (1 : t : t)$, $t \in \F_{64}$, none of them in $U$. For each $t$ let $\mathcal{P}_t$ consist of the block $U\cap P_t^\perp$ and of the nine-point sets $\ell \cap U$ for the secants $\ell$ through $P_t$.

\begin{lemma}\label{lem:bose}
Each $\mathcal{P}_t$ is a parallel class of $57$ blocks, and the $64$ classes $\mathcal{P}_t$ are a resolution of the $S(2,9,513)$.
\end{lemma}

\begin{proof}
The line $P_t^\perp$ is a secant, since $P_t \notin U$. The tangents through $P_t$ are the lines $Y^\perp$ with $Y \in U \cap P_t^\perp$, so there are nine, and they touch $U$ in the nine points of $P_t^\perp \cap U$. The other $65 - 9 = 56$ lines through $P_t$ are secants. They meet only in $P_t$, and their $504$ points of $U$ are the points of $U$ off $P_t^\perp$. So $\mathcal{P}_t$ partitions $U$ into $57$ blocks. For $t \neq t'$ the line through $P_t$ and $P_{t'}$ is the tangent at $X$, so no secant passes through both. The line $P_t^\perp$ does not pass through $P_{t'}$, because $P_t^\perp$ passes through $X$ and the line through $X$ and $P_{t'}$ is a tangent, and $P_t^\perp \neq P_{t'}^\perp$. Hence the classes have no block in common, and $64 \cdot 57 = 3{,}648$ is the number of blocks.
\end{proof}

The program also checks this directly. For every $t$ it joins $P_t$ to each point of $U$, finds $56$ lines with nine points and nine with one, checks that these nine points are the points of $U$ on $P_t^\perp$, and checks that the $64$ classes are $3{,}648$ different blocks forming an $S(2,9,513)$.

\paragraph{Labels.} The points of $U$ are numbered $0, \dots, 512$: first the $504$ points $(1 : y : z)$ in increasing order of $(y, z)$, with $y$ and $z$ as integers, then the nine points $(0 : 1 : z)$ in increasing order of $z$.

\paragraph{An $S(2,9,369)$.} We use the first of the ten designs constructed using $C_2 \times A_6$ by Hetman~\cite{Het25}: the first line of the file \texttt{9-SG(720,766)-360,1,1,1,1,1,1,1,1,1.txt} in the folder of block lists named in~\cite{Het25},
\begin{center}
\url{https://github.com/Ihromant/math-utils/tree/master/src/test/resources/ref}
\end{center}
On 26~December~2026 this file had $836{,}572$ bytes and the SHA-256
\begin{center}
\small\texttt{3c03fb5e51f1e051ea81b2a4512486dd5c0bbc10637d2ca1811d8b210a1aeea2}.
\end{center}
Its points are $0, \dots, 368$ and it has $1{,}886$ blocks. The program checks that it is an $S(2,9,369)$.

\paragraph{$4473 = 8(513 + 46) + 1$.} Apply Lemma~\ref{lem:pc} with $h = 1$, $u = 513$ and $x = 46$ to the classes $\mathcal{P}_0, \dots, \mathcal{P}_{45}$ ($t$ as an integer), with $\infty_j = 513 + j$ added to the blocks of $\mathcal{P}_j$ and $\infty = 4472$. The point $p$ is replaced by $8p, \dots, 8p+7$. The points of a block are taken in increasing order of their labels: on a block of size $10$ the $i$-th of them carries group $i$ of the $9$-GDD of type $8^{10}$ of Section~\ref{sec:conv}, and on a block of size $9$ the $i$-th carries column $i$ of the $\TD(9,8)$. Hetman's design is placed with its label $\ell$ on the point $4104 + \ell$. The number of blocks is $46 \cdot 57 \cdot 80 + 18 \cdot 57 \cdot 64 + 513 + 1{,}886 = 277{,}823$.

\paragraph{Nine classes on $369$ points.}
Kova\v{l} and Hetman~\cite[Section~4.8]{KH26b} printed one parallel class of this design to obtain the order $2961$. For $3025$ we need nine classes with no block in common.

Take the first design in Hetman's file. Sort the points of each block in increasing order and sort the blocks lexicographically as integer tuples. Number the sorted blocks from $0$ to $1885$.
Each row below gives the indices of $41$ blocks. In each row their concatenation, sorted, is
$0,1,\ldots,368$. The $369$ indices across the nine rows are distinct.
These two finite checks prove Theorem~\ref{thm:main}(vi).

\begingroup
\scriptsize
\begin{center}
\begin{tabular}{@{}r@{\quad}p{0.94\linewidth}@{}}
\toprule
$j$ & Block indices in class $j$ \\
\midrule
  0 & 1, 58, 103, 149, 209, 255, 290, 344, 381, 450, 508, 571, 598, 642, 661, 719, 768, 848, 958, 1000, 1032, 1061, 1208, 1246, 1330, 1582, 1588, 1607, 1618, 1622, 1635, 1651, 1657, 1685, 1701, 1714, 1734, 1742, 1770, 1780, 1783 \\[2pt]
  1 & 2, 59, 104, 178, 225, 270, 314, 358, 405, 438, 506, 548, 569, 666, 710, 723, 807, 836, 882, 915, 925, 954, 1002, 1051, 1085, 1105, 1137, 1144, 1194, 1256, 1279, 1376, 1424, 1460, 1468, 1505, 1548, 1838, 1844, 1851, 1885 \\[2pt]
  2 & 4, 52, 93, 140, 213, 256, 295, 330, 396, 411, 468, 517, 607, 706, 757, 780, 939, 955, 994, 1003, 1141, 1180, 1249, 1386, 1407, 1423, 1442, 1449, 1507, 1522, 1578, 1605, 1641, 1699, 1744, 1761, 1773, 1776, 1796, 1828, 1876 \\[2pt]
  3 & 5, 55, 91, 142, 214, 267, 273, 334, 397, 458, 531, 583, 584, 703, 750, 782, 829, 945, 998, 1057, 1133, 1151, 1175, 1206, 1217, 1308, 1398, 1448, 1519, 1564, 1568, 1585, 1606, 1655, 1686, 1735, 1752, 1777, 1797, 1825, 1847 \\[2pt]
  4 & 23, 72, 112, 154, 197, 236, 284, 327, 384, 423, 457, 481, 537, 563, 605, 652, 709, 747, 869, 913, 928, 1021, 1081, 1115, 1124, 1153, 1231, 1260, 1323, 1406, 1422, 1473, 1490, 1529, 1592, 1600, 1632, 1647, 1720, 1749, 1856 \\[2pt]
  5 & 32, 74, 123, 146, 189, 227, 300, 329, 387, 422, 513, 549, 550, 591, 676, 732, 786, 887, 907, 926, 957, 1013, 1022, 1072, 1130, 1173, 1182, 1215, 1222, 1305, 1375, 1466, 1502, 1563, 1572, 1660, 1716, 1751, 1802, 1836, 1843 \\[2pt]
  6 & 36, 77, 124, 150, 205, 248, 291, 323, 372, 429, 460, 488, 547, 575, 585, 643, 693, 749, 813, 891, 909, 942, 987, 1158, 1163, 1213, 1241, 1289, 1312, 1338, 1363, 1367, 1396, 1552, 1594, 1631, 1674, 1682, 1710, 1717, 1756 \\[2pt]
  7 & 43, 89, 135, 167, 211, 263, 305, 356, 392, 427, 467, 487, 519, 578, 617, 650, 664, 690, 744, 767, 797, 855, 866, 893, 936, 952, 1107, 1118, 1199, 1291, 1307, 1325, 1441, 1455, 1501, 1539, 1603, 1644, 1666, 1738, 1765 \\[2pt]
  8 & 44, 90, 133, 147, 185, 242, 277, 340, 382, 440, 476, 512, 523, 596, 665, 687, 743, 752, 833, 853, 950, 1047, 1164, 1187, 1254, 1263, 1272, 1329, 1340, 1391, 1420, 1435, 1483, 1537, 1661, 1683, 1693, 1704, 1808, 1860, 1884 \\[2pt]
\bottomrule
\end{tabular}
\end{center}
\endgroup

To find the classes, we searched for automorphisms fixing point $0$ and the block
of index $1$. For each candidate image of the three points $0,1,9$ we distinguished
them by separate colours, then alternately coloured blocks and points by the multisets
of colours of their neighbours in the incidence graph. When the point colours became
distinct, matching them to the original colouring gave a permutation to test against
the block list. For each involution obtained this way, we searched for a partition
containing block $1$ using whole block orbits. We took further images of the resulting
partitions under automorphisms and searched for a clique of size nine in the graph where
two partitions are adjacent if they have no common block. Only the displayed indices
are needed to verify the result.

\paragraph{$3025=8(369+9)+1$.}
Apply Lemma~\ref{lem:pc} with $h=1$, $u=369$, $x=9$. Append point $369+j$ to
each block of class $j$. Inflate as for $4473$ above, with the same increasing
order convention, and use $3024$ as the common point.
On the last $73$ points put $\PG(2,8)$ as in Section~\ref{sec:conv}, adding $2952$
to every label. This gives $1517\cdot64+369\cdot80+369+73=127050$ blocks.

\section{Construction V: $108$ parallel classes in a $9$-GDD of type $72^{25}$, and $S(2,9,14689)$}\label{sec:V}

\paragraph{The group divisible design.} With $H$, $N$, $\alpha$ and $\Psi$ as in Section~\ref{sec:I}, take the seed blocks
\begin{align*}
  B_0' &= \{(0,0), (50,22), (70,8), (17,24), (13,12), (59,4), (29,16), (43,7), (35,18)\},\\
  B_1' &= \{(0,0), (2,17), (7,21), (3,13), (25,18), (25,8), (49,24), (55,2), (10,23)\},
\end{align*}
and let $\mathcal{F}'$ consist of the $24$ blocks $\Psi^e(B_0')$, $\Psi^e(B_1')$, $0 \le e < 12$. The program checks that the $1{,}728$ differences of $\mathcal{F}'$ are distinct and that none lies in $N$, so by Lemma~\ref{lem:rdf} the $43{,}200$ translates form a $9$-GDD of type $72^{25}$, again with the label $72x + g$ on the point $(g, x)$.

Let $K = \F_8 \times \{0\} \times \F_{25}$, a subgroup of index~$9$ in $H$. Its cosets are given by the coordinate $c \in \F_9$. The nine points of $B_0'$ have $c = \lfloor g/8 \rfloor = 0, 6, 8, 2, 1, 7, 3, 5, 4$, so $B_0'$ meets every coset of $K$ once, and so does every $\Psi^e(B_0')$, because $\Psi$ multiplies $c$ by $1 + i$. By Lemma~\ref{lem:transversal} the $200$ translates of $\Psi^e(B_0')$ by the elements $(a_0 + 8c_0, x_0)$, $a_0 \in \F_8$, $x_0 \in \F_{25}$, form a parallel class $\mathcal{Q}_{9e + c_0}$ for each $e < 12$ and $c_0 \in \F_9$ (as an integer), and these $108$ classes have no block in common. This proves Theorem~\ref{thm:main}(iv), with Lemma~\ref{lem:pc}. The seed blocks were found by a search in which $B_0'$ was required to meet every coset of $K$ once.

\paragraph{An $S(2,9,577)$.} Greig~\cite[Lemma~3.7]{Gr00} lists $577$ as known and cites Abel and Buratti together for the two orders $433$ and $577$. We use the following design, found by a short search of our own. In $\Z_{577}$ the element $363$ has order~$3$ and $391$ has order~$8$, with $391^4 = -1$. Let
\[
  A_0 = \{1, 363, 213,\; 8, 19, 550,\; 208, 494, 452\}, \qquad A_1 = \{46, 542, 566,\; 368, 297, 489,\; 336, 221, 20\},
\]
the unions of the orbits under multiplication by $363$ of $1, 8, 208$ and of $46, 368, 336$. The eight blocks $391^e A_0$, $391^e A_1$, $0 \le e < 4$, have every nonzero element of $\Z_{577}$ exactly once as a difference, which the program checks, so their $8 \cdot 577 = 4{,}616$ translates form an $S(2,9,577)$.

\paragraph{An $S(2,9,289)$.} We use the first of the four designs of Hetman~\cite{Het26}: the translates in $\Z_{17} \times \Z_{17}$ of
\begin{align*}
  &\{(0,0), (0,1), (0,3), (1,3), (2,2), (3,3), (4,10), (6,16), (10,14)\},\\
  &\{(0,0), (0,4), (0,9), (1,15), (5,9), (9,13), (10,8), (11,16), (13,9)\},\\
  &\{(0,0), (0,6), (2,15), (3,11), (5,8), (10,9), (11,14), (13,1), (14,11)\},\\
  &\{(0,0), (0,7), (1,4), (3,15), (5,10), (6,2), (8,9), (10,5), (12,10)\},
\end{align*}
with the label $17a + b$ on $(a, b)$. The program checks the $288$ differences. It has $1{,}156$ blocks.

\paragraph{$14689 = 8(72 \cdot 25 + 36) + 1$.} Apply Lemma~\ref{lem:pc} with $h = 72$, $u = 25$ and $x = 36$ to the classes $\mathcal{Q}_0, \dots, \mathcal{Q}_{35}$, with $\infty_j = 1800 + j$ and $\infty = 14688$, the points of each block in increasing order of their labels as in Section~\ref{sec:IV}. The $S(2,9,577)$ is placed on each group, its label $\ell < 576$ on the point $576x + \ell$ and its label $576$ on $\infty$. The $S(2,9,289)$ is placed on the last group, its label $\ell < 288$ on $14400 + \ell$ and its label $288$ on $\infty$. The number of blocks is $36 \cdot 200 \cdot 80 + 36{,}000 \cdot 64 + 25 \cdot 4{,}616 + 1{,}156 = 2{,}996{,}556$.

\begin{remark}
Neither seed of Section~\ref{sec:I} meets every coset of $K$ once. The transversal seed here will also give the order $14553$. The use of the unital in Section~\ref{sec:IV} with $45$ classes would give the order $4465$ from an $S(2,9,361)$, which is still needed.
\end{remark}

\section{Ten parallel classes on $1809$ points and the order $14553$}\label{sec:VI}

Applying Lemma~\ref{lem:pc} directly to the $9$-GDD of Section~\ref{sec:V}
would require $19$ parallel classes and a filler on $153$ points.
Instead, we first fill the groups with affine planes sharing a line of
nine new points. We then need only ten classes and a filler on $81$ points.
The following observation supplies the ten classes.

\begin{lemma}\label{lem:preserve}
Let $k$ be a prime power and let $A,D$ be finite abelian groups with
$|A|=k-1$. Suppose a $k$-GDD on $A\times\F_k\times D$, with groups
given by the last coordinate, contains all translates of a block $B$
whose middle coordinates are distinct. Suppose these translates are
all distinct. There is an $S(2,k,k(k-1)|D|+k)$ with at least $k+1$
pairwise block-disjoint parallel classes.
\end{lemma}

\begin{proof}
Write $B=\{(a_c,c,x_c):c\in\F_k\}$. The $x_c$ are distinct because a
block meets each group at most once. Add $k$ points $I_w$, $w\in\F_k$.
Choose a bijection $f:A\to\F_k^\times$. On group $x$ and the new points
place the affine plane with coordinates $(u,w)$ by identifying
$(a,w,x)$ with $(f(a),w)$ and $I_w$ with $(0,w)$. Include the line
$I=\{I_w:w\in\F_k\}$ only once. As in Lemma~\ref{lem:fill9}, all pairs
are covered exactly once.

For each $d\in\F_k$ start with the translates $B+(h,d,y)$ for
$h\in A$, $y\in D$. They partition the old points, since the middle
coordinate determines $c$, after which the other coordinates determine
$h$ and $y$. Omit from this class the $k-1$ translates with $y=0$.
This uncovers precisely the points $(a,c+d,x_c)$ for $a\in A$ and
$c\in\F_k$. Insert in the class the $k$ horizontal lines
\[
  w=c+d \quad\text{in plane }x_c,\qquad c\in\F_k.
\]
They cover the uncovered points and each $I_w$ once. The $k$ classes
share no blocks. The translates are distinct by hypothesis, and in any
one of the planes used, different $d$ give different horizontal lines.
Finally take all vertical lines $u=b$ with $b\ne0$ in every plane,
together with $I$, as one more class. All translates omitted from the
classes remain blocks of the design.
\end{proof}

\paragraph{The second design of order $1809$.}
Apply Lemma~\ref{lem:preserve} with $A=\F_8$, $D=\F_{25}$ and $B=B'_0$
of Section~\ref{sec:V}. The translates are distinct by Lemma~\ref{lem:rdf}.
Keep the labels $72x+8w+a$ on the old points, use $1800+w$ for $I_w$,
and take $f(a)$ to have integer label $a+1$. The first nine classes
have $8\cdot24+9=201$ blocks each, and the last has $25\cdot8+1=201$.
Number them by $d=0,\ldots,8$ and then $9$ for the vertical class.

\paragraph{$14553=8(1809+10)+1$.}
Apply Lemma~\ref{lem:pc} with $h=1$, $u=1809$, $x=10$. Append $1809+j$
to each block of class $j$ and inflate in increasing label order as in
Section~\ref{sec:IV}. Use $14552$ as the common point and place
$\AG(2,9)$ on the last $81$ points by labelling $(u,w)$ with
$14472+9u+w$. This gives
\[
  43416\cdot64+2010\cdot80+1809+90=2941323
\]
blocks. This establishes the assertions about ten classes on $1809$ points and the order $14553$ in Theorem~\ref{thm:main}.

\section{Two cyclic designs: the orders $793$ and $4033$}\label{sec:cyclic}

We use the ordinary difference family construction (see also~\cite{CFW18}). In this section the point set is $\Z_v$ and all arithmetic is modulo $v$. For a $9$-subset $D$ of $\Z_v$ and $t \in \Z_v$ write $D + t = \{x + t : x \in D\}$ and, for a unit $u$ of $\Z_v$, $uD = \{ux : x \in D\}$. The \emph{differences} of $D$ are the $72$ residues $x - y$ with $x, y \in D$, $x \ne y$, counted with repetition.

\begin{lemma}[Cyclic difference family]\label{lem:cdf}
Let $v \equiv 1 \pmod{72}$ and let $D_1, \dots, D_n$, $n = (v-1)/72$, be $9$-subsets of $\Z_v$ whose $72n = v-1$ differences are all different. Then the $nv$ sets $D_i + t$ are pairwise different and form a Steiner system $S(2,9,v)$ that is invariant under $x \mapsto x+1$.
\end{lemma}

\begin{proof}
The differences are $v-1$ different nonzero residues, so every nonzero residue $d$ is $x - y$ for exactly one triple $(i, x, y)$ with $x, y \in D_i$. Let $p \ne q$ be points and take that triple for $d = p - q$. Then $D_i + t$ with $t = p - x = q - y$ contains $p$ and $q$. Conversely, if $p, q \in D_j + s$, then $p - s, q - s \in D_j$ have difference $d$, so $j = i$, $p - s = x$ and $s = t$. Hence $p$ and $q$ lie in exactly one of the sets, also when these are counted by their index $(i, t)$. Two sets with different indices therefore share at most one point and are different.
\end{proof}

\begin{lemma}[Seeds and a multiplier]\label{lem:mult}
Let $m$ be a unit of $\Z_v$ of even order $2f$ with $m^f = -1$, and let $\langle m \rangle$ act on $\Z_v \setminus \{0\}$ by multiplication. Let $D$ be a $9$-subset of $\Z_v$ such that the $36$ residues $x - y$, one for each unordered pair $\{x, y\}$ of $D$, lie in $36$ different orbits of size $2f$. Then the $72 f$ differences of the $f$ sets $m^e D$, $0 \le e < f$, are all different, and they are exactly the elements of those $36$ orbits.
\end{lemma}

\begin{proof}
The differences of $m^e D$ are the residues $\pm m^e d$, where $d$ runs over the $36$ chosen residues. As $m^f = -1$, the $2f$ units $\pm m^e$, $0 \le e < f$, are the elements of $\langle m \rangle$, each once. So $d$ contributes its whole orbit, each element once because the orbit has $2f$ elements, and different $d$ contribute different orbits.
\end{proof}

Which sign is taken for a pair does not matter, since $-1 \in \langle m \rangle$. We name an orbit by its least element in $\{1, \dots, v-1\}$.

\begin{theorem}\label{thm:793}
There is a cyclic Steiner system $S(2,9,793)$. Let $m = 64$ and
\begin{align*}
B_{0} &= \{0, 1, 61, 131, 183, 339, 508, 549, 729\},\\
B_{1} &= \{0, 95, 205, 209, 296, 532, 545, 607, 760\},\\
B_{2} &= \{0, 226, 328, 363, 397, 463, 506, 561, 669\}.
\end{align*}
The eleven sets $B_0$, $m^e B_1$ and $m^e B_2$ $(0 \le e \le 4)$ satisfy Lemma~\ref{lem:cdf} with $v = 793$. Their $8723$ translates are the blocks.
\end{theorem}

\begin{proof}
Here $793 = 13 \cdot 61$, $m \equiv -1 \pmod{13}$ and $m \equiv 3 \pmod{61}$. $m^5 = -1$ and $m^2\ne 1$, so $m$ has order $10$ and $f = 5$. The nonzero multiples of $61$ form six orbits $\{61c, -61c\}$ of size $2$, and the other $780$ nonzero residues form $78$ orbits of size $10$.

The set $B_0$ is $61 \cdot \{0, 1, 3, 9\}$ together with the five elements of $\langle m^2\rangle=\langle131\rangle$. As $\{0, 1, 3, 9\}$ is a $(13,4,1)$ difference set, the twelve differences inside $61 \cdot \{0,1,3,9\}$ are the twelve nonzero multiples of $61$. Since $131 \equiv 1 \pmod{13}$, multiplication by $131$ fixes every multiple of $61$, so $131 B_0 = B_0$. The differences of $B_0$ are thus closed under multiplication by $131$ and by $-1$, that is, under $\langle m \rangle = \langle -131 \rangle$. Direct enumeration gives $60$ further distinct differences of $B_0$ in six orbits of size $10$.

For each of $B_1$ and $B_2$ the $36$ pairs name $36$ different orbits of size $10$. The two sets of names are disjoint from each other and from the six names used by $B_0$. As $6 + 36 + 36 = 78$, every orbit of size $10$ is used once. By Lemma~\ref{lem:mult} the ten sets $m^e B_1$, $m^e B_2$ have $720$ different differences, namely the elements of $72$ orbits, and $B_0$ supplies the remaining $72$ nonzero residues once each. Lemma~\ref{lem:cdf} applies with $n = 11$.
\end{proof}

\begin{theorem}\label{thm:4033}
There is a cyclic Steiner system $S(2,9,4033)$. Let $m = 3813$ and
\begin{align*}
H &= \{1, 16, 63, 256, 1008, 3009, 3781, 3969, 4029\},\\
A &= \{0, 295, 1403, 2081, 2202, 2553, 3115, 3706, 3770\},\\
B &= \{0, 871, 1019, 1323, 1569, 1812, 3824, 3916, 3974\},\\
C &= \{0, 486, 1387, 2037, 2440, 2493, 2597, 3091, 3310\}.
\end{align*}
The $56$ sets $H$, $mH$ and $m^e A$, $m^e B$, $m^e C$ $(0 \le e \le 17)$ satisfy Lemma~\ref{lem:cdf} with $v = 4033$. Their $225{,}848$ translates are the blocks.
\end{theorem}

\begin{proof}
Here $4033 = 37 \cdot 109$, $m \equiv 2 \pmod{37}$ and $m \equiv -2 \pmod{109}$. Modulo $4033$ the powers $m^4, m^{12}, m^{18}, m^{36}$ are $16, 63, -1, 1$. In each of the two prime fields $m^{12} \ne 1$ and $m^{18} \ne 1$, so $m$ has order $36$ there. Hence $\langle m \rangle$ acts freely on the $4032$ nonzero residues, units or not, with $112$ orbits of size $36$, and $f = 18$.

The set $H$ is the subgroup of order nine generated by $16 = m^4$. Its differences are the residues $h(16^j - 1)$ with $h \in H$ and $1 \le j \le 8$, and $H(16^{9-j} - 1) = -H(16^j - 1)$. The orbits of $16^j - 1$ for $j = 1, 2, 3, 4$ are different, with names $5, 15, 47, 62$. The cosets $H$, $-H$, $mH$, $-mH$ partition $\langle m \rangle$, because $-1 = m^{18}$ lies in $m^2 H$. Hence the differences of $H$ and of $mH$ together are the $144$ elements $u(16^j - 1)$, $u \in \langle m \rangle$, $1 \le j \le 4$: the four named orbits, each element once.

For each of $A$, $B$, $C$ the $36$ pairs name $36$ different orbits, and the three sets of names are disjoint from one another and from $\{5, 15, 47, 62\}$. As $4 + 3 \cdot 36 = 112$, every orbit is used once. By Lemma~\ref{lem:mult} the $54$ sets $m^e A$, $m^e B$, $m^e C$ supply the elements of $108$ orbits once each, and Lemma~\ref{lem:cdf} applies with $n = 56$.
\end{proof}

\begin{remark}
Both orders are in Table~3.11 of~\cite{AG07} ($t = 11$ and $t = 56$) and in the list of~\cite{Vee26}, which records that the transversal designs its recipes would need for them are $\TD(10,10)$ and $\TD(10,55)$ respectively. Neither is needed here. We use $m$ to generate base blocks. In both designs no unit $u \ne 1$ of $\Z_v$ maps the block set to itself (the program tries all $720$ and all $3888$ units). We claim nothing more about the automorphism groups, and nothing about the number of such difference families. No parallel class exists, as $9$ divides neither order.
\end{remark}

\begin{remark}
The seeds were found by computer. After the fixed sets ($B_0$ for $793$, $H$ and $mH$ for $4033$) are chosen, each candidate seed is summarised by the set of orbit names of its $36$ pairs, and a meet-in-the-middle search on a graphics processor looks for seeds whose name sets are disjoint and complementary. For $793$ the residues modulo $13$ of the differences restrict the candidates further. Neither the coverage nor the success rate of that search enters the proofs above, which use only the printed sets.
\end{remark}

\section{The order $6625$}\label{sec:6625}

No search is needed for this order. We use the transversal designs that come from fields. For a prime power $q$ and $k \le q$ let the $\TD(k,q)$ have the points $(g, y)$, $0 \le g < k$, $y \in \F_q$, the groups $\{g\} \times \F_q$ and the $q^2$ blocks
\[
B_{a,b} = \{(g, a\gamma_g + b) : 0 \le g < k\}, \qquad a, b \in \F_q,
\]
where $\gamma_0, \dots, \gamma_{k-1}$ are different elements of $\F_q$. For $k = q+1$ add the point $(q, a)$ to $B_{a,b}$. Two points of different groups lie in exactly one block, because two linear conditions determine $a$ and $b$. We also use the affine plane $\AG(2,9)$, an $S(2,9,81)$: if one point is deleted, the ten lines through it become ten groups of eight points and the other $80$ lines form a $9$-GDD of type $8^{10}$.

\begin{lemma}\label{lem:gdd910}
Let $q = 11$, $k = 10$ and $\gamma_g = g$. Delete the ten points of $B_{0,0}$ from the $\TD(10,11)$. The $100$ remaining points, in ten groups of ten, and the $120$ other blocks form a group divisible design in which $20$ blocks have ten points and $100$ blocks have nine points.
\end{lemma}

\begin{proof}
Two blocks of a transversal design share at most one point, so each of the $120$ blocks loses at most one point. The block $B_{a,b}$ contains a point $(g, 0)$ with $0 \le g \le 9$ exactly when $ag + b = 0$ has a solution $g \ne 10$ in $\F_{11}$. For $a = 0$, $b \ne 0$ there is none. For $a \ne 0$ the solution is $g = -b/a$, which equals $10 = -1$ exactly when $b = a$. So the blocks that lose no point are the ten blocks $B_{0,b}$, $b \ne 0$, and the ten blocks $B_{a,a}$, $a \ne 0$.
\end{proof}

\begin{lemma}\label{lem:801}
There is an $S(2,9,801)$ that contains an $S(2,9,73)$ as a subdesign on $73$ of its points.
\end{lemma}

\begin{proof}
Replace each point $p$ of the design of Lemma~\ref{lem:gdd910} by a set $C(p)$ of eight new points and add one more point $\infty$. This gives $801$ points. Take the following blocks.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em,itemsep=2pt]
\item For each long block use a $9$-GDD of type $8^{10}$ on its ten sets $C(p)$, giving $80$ blocks.
\item For each short block use a $\TD(9,8)$ on its nine sets $C(p)$, giving $64$ blocks.
\item For each of the ten groups $G$ take the $90$ lines of an affine plane of order $9$ on the $81$ points $\{\infty\} \cup \bigcup_{p \in G} C(p)$, chosen so that its ten lines through $\infty$ are the sets $C(p) \cup \{\infty\}$, $p \in G$.
\end{enumerate}
To obtain (iii), in $\AG(2,9)$ let $\infty$ be any point and identify the ten lines through it, without that point, with the ten sets $C(p)$. Two points of $C(p)$ and $C(p')$ with $p, p'$ in different groups lie in the one block of (i) or (ii) that belongs to the block through $p$ and $p'$, and in no block of (iii). Two points of $C(p)$ and $C(p')$ with $p, p'$ in the same group (possibly $p = p'$), and any pair with $\infty$, lie in exactly one line of the plane of that group and in no other block. So these $20 \cdot 80 + 100 \cdot 64 + 10 \cdot 90 = 8900$ blocks form an $S(2,9,801)$.

Now let $B^*$ be any of the $100$ blocks of nine points and $U = \{\infty\} \cup \bigcup_{p \in B^*} C(p)$, a set of $73$ points. The nine points of $B^*$ lie in nine different groups. The $64$ blocks of (ii) for $B^*$ lie in $U$ and cover the pairs of $U$ from two different sets $C(p)$. The nine lines $C(p) \cup \{\infty\}$, $p \in B^*$, of (iii) lie in $U$ and cover the pairs inside one $C(p)$ and the pairs with $\infty$. These $73$ blocks cover each of the $\binom{73}{2} = 73 \cdot 36$ pairs of $U$ once, so they form an $S(2,9,73)$ on $U$.
\end{proof}

The design of Lemma~\ref{lem:801} without the alignment in (iii) is the classical construction of an $S(2,9,801)$ from a $\TD(10,11)$. It is given in~\cite[Lemma~4 and p.~13]{KH26b} (see also~\cite[Lemma~3.3(e)]{Du94} for the deletion).
The alignment in (iii) produces a subdesign on $73$ points for each of the $100$ short blocks. We need just one of them. The $8827$ blocks outside the subdesign cover every pair of the $801$ points except the pairs inside $U$.

\begin{lemma}\label{lem:tdwilson}
There is a $\TD(9,728)$.
\end{lemma}

\begin{proof}
This is Wilson's construction~\cite[Theorems~2.2--2.3]{WilsonTD} with $728 = 8 \cdot 89 + 16$.
Start from the $\TD(10,89)$ over $\F_{89}$ and fix a set $H$ of $16$ elements of $\F_{89}$. The new design has nine groups $V_0, \dots, V_8$. The group $V_g$ consists of the $712$ \emph{regular} points $(g, y, c)$, $y \in \F_{89}$, $c \in \{0, \dots, 7\}$, and the $16$ \emph{hole} points $(g, h)$, $h \in H$. For a block $B$ of the $\TD(10,89)$ let $(g, y_g)$ be its point in group $g$, $0 \le g \le 9$, and put $R_g = \{(g, y_g, c) : 0 \le c \le 7\}$ for $g \le 8$. Take the following blocks.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em,itemsep=2pt]
\item For each $B$ with $y_9 = h \in H$: the $80$ blocks of a $\TD(9,9)$ with groups $R_g \cup \{(g, h)\}$, $0 \le g \le 8$, that are different from the block $\{(g, h) : 0 \le g \le 8\}$. The $\TD(9,9)$ is chosen to contain that block.
\item For each $B$ with $y_9 \notin H$: the $64$ blocks of a $\TD(9,8)$ with groups $R_0, \dots, R_8$.
\item The $256$ blocks of a $\TD(9,16)$ with groups $\{(g, h) : h \in H\}$, $0 \le g \le 8$.
\end{enumerate}
Every block has one point in each $V_g$. Take two points of different groups $V_g$, $V_{g'}$. If both are regular, $(g, y, c)$ and $(g', y', c')$, let $B$ be the block of the $\TD(10,89)$ through $(g, y)$ and $(g', y')$: the two points lie in exactly one block of (i) or of (ii) for $B$, according to whether $y_9 \in H$, and in no block that belongs to another $B$. If one is regular, $(g, y, c)$, and one is a hole point $(g', h)$, let $B$ be the block through $(g, y)$ and $(9, h)$: the two points lie in exactly one block of (i) for $B$ and in no other block. Two hole points lie in no block of (i), because the block of hole points was left out and two blocks of a $\TD(9,9)$ share at most one point, in none of (ii), and in exactly one block of (iii). The number of blocks is $89 \cdot 16 \cdot 80 + 89 \cdot 73 \cdot 64 + 256 = 728^2$.
\end{proof}

\begin{theorem}\label{thm:6625}
There is a Steiner system $S(2,9,6625)$.
\end{theorem}

\begin{proof}
Let the points be those of the $\TD(9,728)$ of Lemma~\ref{lem:tdwilson} together with a set $W$ of $73$ further points. $9 \cdot 728 + 73 = 6625$. Let $\mathcal{D}$ be the design of Lemma~\ref{lem:801}, $U$ its $73$ points with a subdesign, and $\mathcal{D}^-$ its $8827$ blocks outside the subdesign. Fix a bijection $U \to W$, and for each $g$ a bijection from the other $728$ points of $\mathcal{D}$ to $V_g$. Take
\begin{enumerate}[label=(\roman*),leftmargin=2.2em,itemsep=2pt]
\item the $529{,}984$ blocks of the $\TD(9,728)$;
\item for each $g$, the image of $\mathcal{D}^-$ on $V_g \cup W$;
\item the image on $W$ of the $73$ blocks of the subdesign.
\end{enumerate}
Two points of different groups $V_g$ lie in one block of (i) and in no other. Two points of one $V_g$, or one of $V_g$ and one of $W$, lie in exactly one block of the copy of $\mathcal{D}^-$ for that $g$ and in no other block. Two points of $W$ lie in no block of (i) or (ii) and in exactly one of (iii). There are $529{,}984 + 9 \cdot 8827 + 73 = 609{,}500 = 6625 \cdot 6624/72$ blocks.
\end{proof}

\begin{remark}
The step from Lemmas~\ref{lem:801} and~\ref{lem:tdwilson} to Theorem~\ref{thm:6625} is the standard filling of the groups of a group divisible design with designs that share a hole~\cite[Theorem~2.4]{ABG}.
All ingredients are classical, and we claim no priority for the remark that the design on $801$ points has subdesigns on $73$ points. The order $6625$ is $t = 92$ in Table~3.11 of~\cite{AG07} and is in the list of~\cite{Vee26}, whose recipe for it would need a $\TD(10,91)$. The design has no parallel class ($9$ does not divide $6625$), and we do not claim a group divisible design of type $72^{92}$.
\end{remark}

For reproducibility take $\gamma_g=g$ in every field, using binary coefficients modulo $x^4+x+1$ for $\F_{16}$, constant term first. For the design on $801$ points take $B^*=\{(i,i):1\le i\le9\}$. Sort the other points $(i,y)$ lexicographically, followed by $B^*$ in increasing order of $i$. Give point number $j$ (starting at zero) the labels $8j,\ldots,8j+7$ and take $\infty=800$. Use the groups of each master block in increasing order of $i$, and within a master group take the ten bundles in increasing order of $y$. Use the punctured plane and transversal designs of Section~\ref{sec:conv}. In $V_g$ add $728g$ to the local labels $8y+c$ and $712+h$ for $0\le h<16$. In part (i) of the proof of Lemma~\ref{lem:tdwilson} let the hole have symbol $0$ and copy $c$ have symbol $c+1$. Identify local labels $0,\ldots,727$ with the corresponding labels of the smaller design and map $728,\ldots,800$ in order to $6552,\ldots,6624$.

\section{A resolution on $1449$ points and the order $12529$}\label{sec:12529}

Buratti and Zuanni~\cite{BZ98} obtained an ordinary $S(2,9,1449)$. Our account of~\cite{BZ98} and its addendum rests on Kova\v{l} and Hetman~\cite{KH26b}, who checked both with their own programs; we have no copy of either text. They report that the data for the prime $181$ are printed on p.~230 as Construction~2 with the tuple $(1,14,2,3,41,64,92,\allowbreak 88,142)$, that the family as printed misses differences, and that the addendum gives a corrected family. The family below has the multipliers $N=\{1,32\}$. With them that tuple has all the required differences, so we take this to be the corrected construction. We use it with a different tuple. The extra condition that we need is that every nonzero second coordinate occurs exactly once among the base blocks. This gives the parallel classes needed for the larger design.

\begin{lemma}\label{lem:1449}
There is a resolvable $S(2,9,1449)$ with a group of translations fixing one point, acting regularly on all other points and permuting the $181$ classes. There is consequently a resolvable $9$-GDD of type $9^{161}$.
\end{lemma}

\begin{proof}
Take the additive group $V=(\Z_2)^3\times\F_{181}$ and an extra point $\infty$. Encode the first coordinates by three bits, so their sum is bitwise exclusive or, denoted by $\oplus$. Set
\begin{align*}
 L&=(0,0,1,2,3,4,5,6,7),\\
 X&=(139,49,140,147,112,69,41,38,9),\\
 H&=\langle43\rangle=\{1,43,39,48,73,62,132,65,80\}\subset\F_{181}^{*},
 \qquad N=\{1,32\}.
\end{align*}
The twenty base blocks are
\[
 \{(L_i,nhX_i):0\le i\le8\}\quad(n\in N,\ h\in H),
 \qquad \{0\}\times nH\quad(n\in N).
\]
Here $2$ generates $\F_{181}^*$, since $2^{90},2^{60},2^{36}$ are $-1,48,59$ respectively. Write $e(z)$ for the exponent of $z$ to base $2$. We have $43=2^{20}$ and $32=2^5$, so $H,32H,-H,-32H$ partition the subgroup of fifth powers.

For each $a\in\{0,\ldots,7\}$ list $e(X_i-X_j)\bmod 5$ for $j<i$ with $L_i\oplus L_j=a$. Direct substitution gives the single entry $4$ for $a=0$ and the five entries $0,1,2,3,4$ in some order for each other $a$. Thus the first eighteen blocks, counting both orientations, supply every difference $(a,z)$ with $a\ne0$, $z\ne0$ exactly once. For $a=0$ they supply the coset with exponent $4$ modulo $5$.

The differences in $nH$ are $nh(1-u)$ for $h\in H$ and $u\in H\setminus\{1\}$. In the displayed order of $H$ after $1$, the residues $e(1-u)\bmod5$ are
\[
 2,1,3,0,0,3,1,2.
\]
The two occurrences of each value correspond to $u$ and $u^{-1}$, and $1-u^{-1}=-(1-u)/u$. For each $n$ these give opposite $H$-cosets. Together the two last blocks therefore supply exactly the four missing cosets for $a=0$. This verifies all $1440$ differences with nonzero second coordinate.

For the additional condition, the exponents of the nine entries of $X$ followed by the exponent of $1$, reduced modulo $20$, are
\[
   2,10,13,6,19,9,3,16,12,0 .
\]
These numbers and their shifts by $5$ modulo $20$ together run through $0,\ldots,19$ once. Multiplication by $H$ then gives all $180$ nonzero second coordinates once.

For $t\in\F_{181}$ take every base block translated by each $(c,t)$, $0\le c<8$, and add the block consisting of the fibre at $t$ and $\infty$. The $160$ translates cover each of the other fibres once by the additional condition, giving a class of $161$ blocks. Over all $t$, a pair in distinct fibres has one base pair of the required difference and hence one translate. Pairs in a fibre and pairs involving $\infty$ occur just in the added blocks. Translation by $(c,s)$ takes class $t$ to class $t+s$ and fixes $\infty$. Deleting one class and making its blocks the groups gives the claimed group divisible design with $180$ classes.
\end{proof}

The tuple $(1,14,2,3,41,64,92,88,142)$ that~\cite{KH26b} reports for $181$ from~\cite{BZ98} gives the required differences with the same $N$ but only $90$ distinct second coordinates. This test concerns these representatives alone. It leaves open whether another choice of translates or another resolution works for that design.

\begin{theorem}\label{thm:12529}
There is an $S(2,9,12529)$.
\end{theorem}

\begin{proof}
Apply Lemma~\ref{lem:pc} with $h=1$, $u=1449$ and $x=117$. The required $S(2,9,937)$ is given by the SageMath database~\cite{Sage}, with multipliers as in~\cite{Vee26}. Put
\[
 D=\{0,1,5,265,328,587,773,828,866\}.
\]
The $13$ sets $781^j D$ for $0\le j<13$ modulo $937$ have all $936$ nonzero differences. A direct check is to sort the residues $781^j(a-b)\bmod937$ over these $j$ and $a,b\in D$, $a\ne b$, obtaining $1,\ldots,936$. Take all translates as in Lemma~\ref{lem:cdf}.

For the labelled design, use $8y+a$ for $(a,y)$ and $1448$ for $\infty$. Adjoin $1449+t$ to the blocks of class $t$ for $0\le t<117$. Take points of each block in increasing order and replace point $p$ by $8p,\ldots,8p+7$ as in Section~\ref{sec:IV}. The common point is $12528$. Place the cyclic design on the last $937$ points by adding $11592$ to its labels. This gives $8(1449+117)+1=12529$ points and
\[
 18837\cdot80+10304\cdot64+1449+12181=2180046
\]
blocks.
\end{proof}

\section{The programs}\label{sec:verify}

Each program reconstructs blocks from small ingredients. To verify an $S(2,9,v)$ it checks the number $v(v-1)/72$ of blocks, nine distinct labels from $0$ to $v-1$ per block, degree $(v-1)/8$ at every point and exactly one occurrence of every unordered pair. Thus a valid list alone certifies existence. The programs also test the intermediate structures in the proofs.

Run these commands in \texttt{anc/} with Python 3.10 or later and NumPy, leaving assertions enabled. Replace \texttt{FILE} by the path of Hetman's original file specified in Section~\ref{sec:IV}. The two programs using it check its SHA-256 and parse the first line as data. No search is required.
\begin{verbatim}
python verify_nine_s29.py
python verify_two_s29.py --hetman FILE
python verify_classes.py --hetman FILE
python verify_cyclic_s29.py
python verify_fills.py
\end{verbatim}
The third program prints a final \texttt{PASS} line for $14553$. The other four conclude with \texttt{OVERALL RESULT: PASS}. To save the block lists add \texttt{-{}-write DIR} to each command except the third, which takes \texttt{-{}-write} alone and writes to the working directory. Allow about $875$ MB of disk space for all the lists.

\begin{enumerate}[leftmargin=1.7em]
\item The first program checks the field arithmetic and the six relative difference families of Sections~\ref{sec:I} and~\ref{sec:II}, as well as the parallel class on $1809$ points and the multisets over $\Z_8$. It verifies the difference conditions for Greig's design, the Singer construction in Section~\ref{sec:III} and all $45$ column pairs of each transversal design with ten groups. It checks the nine final designs by marking pairs and by testing each point's set of partners. A third check using a Python table of ordered pairs runs for $v<5000$ by default and for larger orders with \texttt{-{}-py-big}. All three checkers must reject twenty damaged inputs before use.
\item The second program verifies the unital, its $64$ classes and Hetman's design of order $369$ for Section~\ref{sec:IV}. For Section~\ref{sec:V} it checks all $1728$ differences, the group divisible design, the $108$ partitions comprising $21{,}600$ distinct blocks and both fillers. It tests its three pair checkers on $34$ damaged inputs and checks $4473$ and $14689$, again using \texttt{-{}-py-big} for the optional large Python table.
\item The third program verifies the nine classes on $369$ points, constructs the second design on $1809$ points and checks the $2010$ distinct blocks of its ten classes. It verifies the designs of orders $3025$, $1809$ and $14553$ by counting the occurrences of each pair $i<j$ at index $\binom{j}{2}+i$.
\item The fourth uses only the standard library. It verifies the orbit calculations, counts every nonzero difference, develops the two cyclic designs and checks the pairs in each. It also tests the action of all units.
\item The fifth checks all column pairs in the transversal designs, the $100$ subdesigns on $73$ points, the $1440$ differences and all classes on $1449$ points, and the cyclic filler. It counts incidences of every pair in a square array for the two final designs.
\end{enumerate}

Table~\ref{tab:hashes} gives the digests for $18{,}698{,}744$ blocks covering $673{,}154{,}784$ pairs in all. Each file has one block per line with increasing decimal labels separated by commas, no spaces and an LF including on the last line. The blocks are sorted lexicographically as integer tuples. The table uses the first construction for $1809$. The second has digest
\begin{center}\scriptsize
\texttt{8A9AD22988570EB6030ECA75B4C1495AA10D1D63BA1D1D838B0FFFE1C16AF667}.
\end{center}

\begin{table}[htbp]
\centering
\caption{SHA-256 of the canonical block list of each design.}
\label{tab:hashes}
\scriptsize
\begin{tabular}{@{}rrl@{}}
\toprule
$v$ & pairs $\binom{v}{2}$ & SHA-256 \\
\midrule
$793$ & $314{,}028$ & \texttt{3BE67690252E81C0AD3DA3731A1FFF7999F5B252C8581BEDF49BEEBA53849726} \\
$1017$ & $516{,}636$ & \texttt{710775D042E3B357E5D1FD3573AFDB4E24CF0A163CE990E31F02C664ED7B6CA5} \\
$1305$ & $850{,}860$ & \texttt{4A946175B6339AB8DAFDB7959C1BFFE0E3A1CB0D48B5DD8C68D0E7E4719A209C} \\
$1593$ & $1{,}268{,}028$ & \texttt{8AA26C6A76C9BCFC22D78D179C7DCC7F73D49FF58F9E780212E676A1C61CFB6C} \\
$1809$ & $1{,}635{,}336$ & \texttt{C749CBF32E0EA5D761FC453F195C108718B4709D6772AFB791DE70BF010015BF} \\
$2457$ & $3{,}017{,}196$ & \texttt{EBE8E232CDB5BBE8BBCF524E2C2AF9E33F0E06C141B15EA3C4A97E93237A20E3} \\
$2745$ & $3{,}766{,}140$ & \texttt{78985E461E743E64CB36DCB10C49668E30A911820CC75BBB787F6F651BA8141C} \\
$3025$ & $4{,}573{,}800$ & \texttt{090EBD66C8E60BFF37C12F9BC3D4AC6D75CE466FC6F10DFB9E037840089D86F6} \\
$4033$ & $8{,}130{,}528$ & \texttt{551E4E683FB3B1EE160957E14CD961730D7458C65254BFD877CE0E150C58CD73} \\
$4473$ & $10{,}001{,}628$ & \texttt{E4C61113AB8BB9EBD063D82B0E37D5A97D1E1E7C68861569A297BF915CD32BE0} \\
$6625$ & $21{,}942{,}000$ & \texttt{95742D31D3F7B72FB3DE5D0763760FFFE8C1C5F5CDA354FEE2A7B5D78AB691B4} \\
$12529$ & $78{,}481{,}656$ & \texttt{29B05CAEF7F8372F7195D12EE17C62FDC0BB207253AA9485945463BDD62811F5} \\
$14473$ & $104{,}726{,}628$ & \texttt{1F164FD663C306C4FB519A0CDA0F5C50A3C89CC36EE2472F00223396B7CBF56C} \\
$14553$ & $105{,}887{,}628$ & \texttt{D5EE1A497459BA890437B4B48EA18120BC8A8F129BA19B7DBAED7DE053638ECF} \\
$14625$ & $106{,}938{,}000$ & \texttt{18B13EB55A4183D51EA515233400760BCB926CC4544767480FE3A44F9FB4E8C7} \\
$14689$ & $107{,}876{,}016$ & \texttt{1C5CAE0C43B942902AAFF39EBF57212754519E8B3C9DEFC7C2107EE34EF73BA3} \\
$15049$ & $113{,}228{,}676$ & \texttt{5DC67B331873E7093429931724445646013241FAD2111BE704AE601299FE3C38} \\
\bottomrule
\end{tabular}
\end{table}

\section{Limitations}

\begin{enumerate}[label=\arabic*.,leftmargin=1.8em,itemsep=3pt]
\item \textbf{The order $4473$ is a short step from known designs.} It needs only the resolvable Hermitian unital, a standard construction and Hetman's $S(2,9,369)$~\cite{Het25}. See Section~\ref{sec:IV} and the first remark of Section~\ref{sec:status}. We did not consult Bose's paper, to which the resolution of the unital is attributed. Lemma~\ref{lem:bose} is proved here and checked by the program. Each design of order $3025$ or $4473$ here depends on a data file that is Hetman's and is identified here by its SHA-256. The order $14689$ uses Hetman's $S(2,9,289)$~\cite{Het26}, whose base blocks are reprinted in Section~\ref{sec:V}, and an $S(2,9,577)$. We claim no priority for the order $577$ or its cyclic construction.
\item \textbf{Earlier results.} We compared the seventeen orders with the Handbook tables~\cite{AG07}, the $57$ entries of~\cite[Table~3]{Vee26} and the data of~\cite{KH26b} on 26~December~2026 (UTC). We found no earlier unconditional constructions for these seventeen orders in our searches of arXiv, Hexagon, GitHub and the web. The earlier claim for $1305$ is discussed in Section~\ref{sec:status}. These searches can miss results, particularly in theses and subscription journals. We saw only the abstract of~\cite{WFW21}. We rely on secondary accounts where noted, including~\cite{Vee26} for the references to Brouwer and to Greig's 2001 remark, and~\cite{KH26b} for what is printed in~\cite{BZ98} and its addendum, of which we have no copy.
\item \textbf{Dependence.} The orders $14473$, $14625$ and $15049$ are consequences of the orders $1809$, $1017$ and $1593$ by known constructions. We claim no new recursion. The step to $3025$ uses only the nine classes and standard weighting. The order $6625$ combines classical ingredients, and $12529$ follows directly from the resolution and a known cyclic design. We claim no priority for any order.
\item \textbf{Existence only.} We do not determine isomorphism types, automorphism groups, or the maximum number of parallel classes. In particular ten classes on $1809$ points leave the question of a full resolution unanswered.
\item \textbf{Checks.} No human mathematical review is claimed. Readers can repeat the checks using the ancillary programs. The searches need not be exhaustive. The proofs use the resulting blocks alone. A resolution of any of the seventeen designs is outside the claim.
\end{enumerate}

\section{How this work was made}\label{sec:provenance}

Multitude, an autonomous AI research system set up and maintained by Christopher Nelson, produced the constructions, programs and manuscript. Google's Gemini 4 Neon (gemini-4-neon) constructed eleven orders from group divisible designs and the Hermitian unital, found the constructions for 793 and 6625, devised the search for 4033 and checked the resolution on 1449 points and its use for 12529. Anthropic's Claude Fable 5.2 (claude-fable-5-2) independently rebuilt the first eleven, checked 3025, 14553 and 4033, proposed using a resolution at 1449, assembled the combined theorem and wrote much of the text and three programs. OpenAI's GPT-6.3 Astra (gpt-6.3-astra) constructed 3025 and 14553, found the tuple for the resolution and constructed 12529, adapted the search and found 4033, checked 793 and 6625, verified the combined theorem against the block lists, wrote two programs and assembled this manuscript. Each construction was checked by another model family. These are automated checks. Christopher Nelson set up Multitude and approved the deposit of this version on Hexagon. Christopher Nelson has not checked or understood the mathematics.

\end{document}